\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The inducibility of the five-leaf tree A5},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Bell}{\mathcal{B}}
\newcommand{\Jopen}{\operatorname{int} J}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\score}{\Phi}
\newcommand{\tree}{\mathcal{T}}
\newcommand{\val}{\mathcal{V}}

\title{The inducibility of the five-leaf tree \(A_5\)}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(A_5\) be the rooted binary tree whose branches are a leaf and a
balanced four-leaf tree. We determine the limiting maximum proportion
of five-element leaf sets inducing \(A_5\), answering a question of
Czabarka, Sz\'ekely and Wagner. A polynomial identity reduces the problem
to the vertices whose subtrees contain more than six sevenths of the
leaves. These vertices form a path, and every fixed bound on its length
forces a positive loss in the limiting density. We express the
inducibility as a maximum over infinite sequences of masses along this
path. The maximizing sequence is unique, and the ratios of successive
masses outside the subtrees, read towards the root, converge to
\((\sqrt{3}-1)/2\). We give a rational certificate locating the
inducibility in an interval of width \(10^{-25}\) near \(0.2471550276\).
\end{abstract}

\section{Introduction}

A binary tree in this paper is rooted, each vertex has either two
children or none, and the children are unordered. A set of leaves
induces a tree as follows. Take the union of the paths from their lowest
common ancestor to the selected leaves, root it at that ancestor and
suppress each vertex with just one child. Write \(A_5\) for the tree
whose root has a leaf as one branch and two pairs of sibling leaves
joined at a common root as the other.

For a tree \(\tree\) with \(n\ge 5\) leaves, write \(d(\tree)\) for the
proportion of its \(\binom n5\) five-element leaf sets inducing \(A_5\).
Let \(i_n\) be the maximum of \(d(\tree)\) over these trees. Czabarka,
Sz\'ekely and Wagner \cite[Question~1]{CSW} asked for the inducibility
\(I(A_5)=\lim_{n\to\infty}i_n\) of this tree, which they denoted by
\(A^5_2\). A simple averaging argument gives existence of the limit.
Delete a uniformly chosen leaf from a tree on \(n+1\) leaves and
suppress the resulting unary vertex. Every five-element set survives
with the same probability and retains its induced tree. Thus the
expected density is unchanged, and \(i_{n+1}\le i_n\).

Dossou-Olory and Wagner \cite[Theorem~1 and Figure~6]{DW} obtained
lower and upper bounds of approximately \(0.247071501785\) and
\(0.247450\), respectively. For the lower bound they started with a
four-leaf tree whose three internal vertices form a path from the root.
They replaced its four leaves by \emph{even} trees, in which the leaf
counts of the two branches at every split differ by at most one.
They suggested that suitable branch proportions might give the
inducibility. Brosch and Puges \cite[Table~3]{BP} improved the upper
bound to \(0.2471566\) using semidefinite programming. More recently,
Romman \cite{Romman} showed that for each fixed choice of positive
proportions in the four-branch construction, a rotation at the root
strictly increases the limiting density.

We show that every sequence of trees with leaf counts tending to
infinity and densities tending to \(I(A_5)\) must have increasingly
long paths of the following kind. Give each vertex mass equal to the
proportion of leaves in its subtree. The vertices of mass
greater than \(6/7\) form a path from the root, which we call the
\emph{spine}. At a spine vertex of mass \(1-v\), the parameter \(v\)
measures the mass already removed in side branches on the way down
from the root. We index these parameters in the opposite direction,
starting at the deepest spine vertex. In this order the parameters
decrease towards zero.

Put \(b=1/7\) and define
\begin{equation}\label{eq:polynomials}
\begin{aligned}
 P(x)&=\frac{15}{7}x^4-2x^5,\\
 H(u,v)&=P(v-u)+30u(v-u)^2(1-v)^2,\\
 T(v)&=(1-v)^4\left(\frac{13}{56}+\frac{11}{8}v\right).
\end{aligned}
\end{equation}
The term \(T\) accounts for the last split of the spine and all its
descendants. Each term \(H\) accounts for one earlier split and its
side branch.

\begin{theorem}\label{thm:main}
The inducibility of \(A_5\) is
\begin{equation}\label{eq:main}
 I(A_5)=
 \max_{b\ge t_0>t_1>\cdots\,\to\,0}
 \left\{T(t_0)+\sum_{j=0}^{\infty}H(t_{j+1},t_j)\right\}.
\end{equation}
There is exactly one maximizing sequence. It satisfies \(0<t_0<b\) and
\begin{equation}\label{eq:ratio}
 \frac{7}{20}<\frac{t_{j+1}}{t_j}<\frac{19}{50}\quad(j\ge0),
 \qquad
 \lim_{j\to\infty}\frac{t_{j+1}}{t_j}=\frac{\sqrt3-1}{2}.
\end{equation}
Moreover,
\begin{equation}\label{eq:decimal}
 0.2471550276057823466394335<I(A_5)<0.2471550276057823466394336.
\end{equation}
\end{theorem}

The threshold \(6/7\) comes from an identity for the change in \(P\)
at a split. Below the threshold, equal splits attain the resulting
bound in the limit. Above it, the two child masses enter the identity
through their product, which allows us to optimize the final split
explicitly. This reduces the tree problem to a supremum over finite
chains in Section~\ref{sec:finite}.

The main difficulty is to control all lengths and all successive
ratios at once. In Sections~\ref{sec:comparison} and~\ref{sec:bellman}
we compare the value of a chain with that of a geometric sequence.
The comparison first yields a contractive recursion on a short interval
of ratios. A derivative estimate then excludes competing ratios even
as they approach one, where the gain from taking a step tends to zero.
Section~\ref{sec:attainment} proves uniqueness and the strict loss for
bounded spine length. Section~\ref{sec:certificate} uses the curvature
bounds from the recursion to certify~\eqref{eq:decimal}.

\section{From trees to finite chains}\label{sec:finite}

Let \(x,y\) be the child masses at an internal vertex, and let \(s=x+y\).
Write
\[
 C(x,y)=30(1-s)x^2y^2,\qquad
 \score(\tree)=\sum_{\text{internal vertices}} C(x,y).
\]
The number of copies of \(A_5\) in \(\tree\) is exactly
\begin{equation}\label{eq:count}
 \sum_{\text{internal vertices}}
 (n-ns)\binom{nx}{2}\binom{ny}{2}.
\end{equation}
Indeed, a copy determines the lowest common ancestor of the four
leaves in its balanced branch. Two leaves lie below each child of
this ancestor, and the fifth lies outside its subtree. Conversely,
any two leaves induce a pair of siblings after suppression, so each
such choice gives a copy with the specified ancestor.

Using \(\binom{k}{2}\le k^2/2\) in~\eqref{eq:count} gives
\begin{equation}\label{eq:relax}
 d(\tree)\le \frac{n^5}{(n)_5}\score(\tree),
 \qquad (n)_5=n(n-1)(n-2)(n-3)(n-4).
\end{equation}
For a fixed finite collection of splits whose masses converge as
\(n\to\infty\), the contribution of these splits to \(d(\tree)\)
converges to the sum of \(C\) at the limiting masses. This follows
term by term from~\eqref{eq:count}.

\begin{proposition}\label{prop:finite}
Let \(S\) be the supremum of
\begin{equation}\label{eq:finite}
 \val_m(t)=T(t_0)+\sum_{j=0}^{m-1} H(t_{j+1},t_j),
 \qquad b\ge t_0>\cdots>t_m=0,
\end{equation}
over \(m\ge0\), with \(t_0=0\) when \(m=0\). Then \(I(A_5)=S\).
More precisely, a tree with \(m+1\) spine vertices satisfies
\(\score(\tree)\le\val_m(t)\) for the parameters of its spine.
\end{proposition}

\begin{proof}
The polynomial \(P\) in~\eqref{eq:polynomials} satisfies
\(P(s)=C(s/2,s/2)+2P(s/2)\). For arbitrary splits, expansion gives
the identity
\begin{equation}\label{eq:potential}
 C(x,y)+P(x)+P(y)-P(s)
 =10xy(x-y)^2\left(s-\frac67\right).
\end{equation}
In a subtree of mass \(s\le6/7\) the right-hand side is nonpositive
at every split. On summation, the terms at internal descendants
cancel and the leaf potentials are nonnegative. Thus the sum of \(C\)
in this subtree is at most \(P(s)\).

Incomparable vertices have disjoint sets of descendant leaves, and
masses strictly decrease on descent. Hence all vertices of mass
greater than \(6/7\) lie on a single path starting at the root. They
are internal since \(n\ge5\). At the last such vertex, of mass
\(s=1-v\), both children have mass at most \(6/7\). The contribution
of this vertex and its descendants is bounded by \(C(x,y)+P(x)+P(y)\).
Writing \(p=xy\), we have
\[
 xy(x-y)^2=p(s^2-4p)=\frac{s^4}{16}-4\left(p-\frac{s^2}{8}\right)^2.
\]
It follows from~\eqref{eq:potential} that the bound is maximized at
the two child masses \(s(1\pm1/\sqrt2)/2\). Both are feasible even
at \(s=1\), since \(1/\sqrt2<5/7\). The maximum equals
\begin{equation}\label{eq:terminal}
 P(s)+\frac{10}{16}s^4\left(s-\frac67\right)=T(v).
\end{equation}
The same formula holds for \(v=b\), when the split no longer affects
the bound.

Read the spine masses from the last vertex to the root as
\(1-t_0,\ldots,1-t_m\), where \(t_m=0\). A parent of mass \(1-u\)
with spine child of mass \(1-v\) has side branch of mass \(v-u\le b\).
The parent and its side branch contribute at most
\[
 C(v-u,1-v)+P(v-u)=H(u,v).
\]
Together with~\eqref{eq:terminal} this proves the asserted bound on
\(\score(\tree)\). For \(0\le u\le v\le b\) we have
\begin{equation}\label{eq:linear}
 0\le H(u,v)\le (15/7+30)(v-u).
\end{equation}
Consequently \(S\) is finite and~\eqref{eq:relax} gives
\(\limsup_{n\to\infty}i_n\le S\).

For the reverse inequality fix a chain in~\eqref{eq:finite}. Starting
with mass one, perform its splits in order from \(t_m\) back to \(t_0\),
then split \(1-t_0\) in the proportions attaining~\eqref{eq:terminal}.
This construction also permits \(t_0=b\). In each side branch and
each of the two terminal branches, perform \(k\) levels of equal splits.
For a branch of mass \(w\) these levels contribute exactly
\[
 P(w)-2^kP(w/2^k)
\]
by~\eqref{eq:potential}. The second term tends to zero as
\(k\to\infty\).

For fixed \(k\), round down \(n\) times each bottom mass, then
distribute the remaining leaves one per part until none remain.
All counts are positive for sufficiently large \(n\). Fill each part
with an arbitrary binary tree of the assigned size. The masses at the
prescribed splits converge to their specified values, and all further
contributions to~\eqref{eq:count} are nonnegative. Taking first the
lower limit in \(n\) and then letting \(k\to\infty\) gives
\(\liminf_{n\to\infty}i_n\ge\val_m(t)\). Taking the supremum proves
the proposition.
\end{proof}

\section{Comparison with a geometric sequence}\label{sec:comparison}

For fixed \(t_0=v\) we seek the best sum of the \(H\)-terms
in~\eqref{eq:finite}. We will construct a continuous function \(F\)
on \([0,b]\) with \(F(0)=0\) satisfying the Bellman equation
\begin{equation}\label{eq:bellman}
 F(v)=\max_{0\le u<v}\{F(u)+H(u,v)\}\qquad(0<v\le b).
\end{equation}
Iterating the maximizing choice and then truncating will identify
\(F(v)\) with the desired supremum. The strict constraint \(u<v\)
matters here, since \(H(v,v)=0\).

Write \(u=rv\). Factoring out \(v^3\) gives \(H(rv,v)=v^3G(r,v)\),
where
\[
 G(r,v)=30r(1-r)^2(1-v)^2
        +\frac{15}{7}v(1-r)^4-2v^2(1-r)^5.
\]
For a constant ratio \(0<r<1\), the sum of the \(H\)-terms is
\(v^3\sum_{j\ge0}r^{3j}G(r,r^jv)\). Its coefficient of \(v^3\) is
\begin{equation}\label{eq:leading}
 \frac{G(r,0)}{1-r^3}=\frac{30r(1-r)}{1+r+r^2}.
\end{equation}
Its derivative has the sign of \(1-2r-2r^2\), so its unique maximum
occurs at \(\rho=(\sqrt3-1)/2\). This suggests comparing with a
geometric sequence of rational ratio close to \(\rho\). Set
\[
 a=\frac{11}{30},\qquad J=\left[\frac7{20},\frac{19}{50}\right].
\]
Both \(a\) and \(\rho\) are interior to \(J\). The sum for ratio \(a\)
is \(v^3q(v)\), where \(q(v)=G(a,v)+a^3q(av)\). Dividing the coefficient
of \(v^i\) in \(G(a,v)\) by \(1-a^{3+i}\) gives
\begin{equation}\label{eq:q}
 q(v)=\frac{6270}{1351}-\frac{2530515}{293027}v
      +\frac{5382358}{1270471}v^2.
\end{equation}

With \(q\) as in~\eqref{eq:q}, the gain in the normalized sum from
changing only the first ratio from \(a\) to \(r\) is
\[
 E(r,v)=G(r,v)+r^3q(rv)-q(v).
\]
Since \(E(a,v)=E(1,v)=0\), there is a polynomial \(Q\) such that
\begin{equation}\label{eq:Q}
 E(r,v)=-(1-r)(r-a)Q(r,v).
\end{equation}
We also put \(W(v)=T(v)+v^3q(v)\). For the numerical estimate we need
a bound for \(H_{uv}(rv,v)=vK(r,v)\), where
\begin{align*}
 K(r,v)={}&60(1-2r)(1-v)^2-60v(1-r)(1-3r)(1-v)\\
          &-\frac{180}{7}v(1-r)^2+40v^2(1-r)^3.
\end{align*}
Subscripts on \(H\) always denote partial derivatives taken before
the substitution \(u=rv\).

\begin{lemma}\label{lem:poly}
For \(0\le v\le b\), the polynomials \(p\) below satisfy
\(\ell\le p\le h\). The first row holds for \(0\le r\le1\).
In the other rows with a free variable \(r\), we take \(r\in J\).
The pair \((n,m)\) gives the degrees in \(r,v\), respectively.
The last two columns are defined in the proof.
\[
\renewcommand{\arraystretch}{1.13}
\begin{array}{lcrrrr}
\hline
 p &(n,m)&\ell&h& L_p& U_p\\
\hline
 Q_r       &(2,2)&20&35&22976&34642\\
 Q(a,v)    &(0,2)&0&3/50&44&60\\
 E_{rr}    &(3,2)&-48&-28&-47254&-28154\\
 E_{rv}    &(4,1)&-2&2&-1885&1270\\
 E_{vv}    &(5,0)&-1/10&1/10&-21&4\\
 W''       &(0,3)&-9&-1&-8215&-1038\\
 K         &(3,2)&9&18&9999&18000\\
 q         &(0,2)&3&47/10&3493&4642\\
 3q+vq'    &(0,2)&9&14&9420&13924\\
\hline
\end{array}
\]
\end{lemma}

\begin{proof}
We give a rational certificate using Bernstein coefficients. For the
ratio interval \([\alpha,\beta]\) specified in the lemma, write
\[
 p\bigl(\alpha+(\beta-\alpha)x,y/7\bigr)
   =\sum_{k=0}^n\sum_{d=0}^m c_{kd}x^ky^d.
\]
Define, for \(0\le i\le n\) and \(0\le j\le m\),
\begin{equation}\label{eq:bernstein}
 B_{ij}=\sum_{k=0}^i\sum_{d=0}^j c_{kd}
 \frac{\binom ik\binom jd}{\binom nk\binom md}.
\end{equation}
By the binomial theorem,
\[
 x^k=\sum_{i=k}^n \frac{\binom ik}{\binom nk}
                  \binom ni x^i(1-x)^{n-i}.
\]
Applying the identity in both variables expresses the rescaled
polynomial on the unit square as a convex combination of the
\(B_{ij}\).

The two integer columns record
\[
 L_p=\left\lfloor 1000\min_{i,j}B_{ij}\right\rfloor,\qquad
 U_p=\left\lceil 1000\max_{i,j}B_{ij}\right\rceil.
\]
For example, the extreme coefficients for \(Q_r\) are
\(11556061509933600/502953395023667\) and \(46800/1351\).
The following pseudocode evaluates~\eqref{eq:bernstein} for all 62
coefficients using rational arithmetic. Missing monomial coefficients
are zero.
\begin{verbatim}
for each row p,n,m:
    (a0,a1) = (0,1) if p is Q_r else (7/20,19/50)
    c = coefficients of expand(p(a0+(a1-a0)*x,y/7)) in x,y
    for i = 0,...,n:
        for j = 0,...,m:
            B[i,j] = 0
            for k = 0,...,i:
                for d = 0,...,j:
                    w = choose(i,k)*choose(j,d)
                    w = w/(choose(n,k)*choose(m,d))
                    B[i,j] = B[i,j] + c[k,d]*w
    output floor(1000*min(B)), ceil(1000*max(B))
\end{verbatim}
In every row \(1000\ell\le L_p\le U_p\le1000h\), as required.
\end{proof}

For \(d=|r-a|\), the first two rows of Lemma~\ref{lem:poly} and
the mean value theorem give
\begin{equation}\label{eq:distance}
 (r-a)Q(r,v)\ge 20d^2-\frac{3}{50}d.
\end{equation}
Completing the square and using~\eqref{eq:Q} gives
\(E(r,v)\le (3/50)^2/80\) on the entire rectangle
\([0,1]\times[0,b]\). Outside \(\Jopen\) we have \(d\ge1/75\),
and for \(r\ge1/2\) we have \(d\ge2/15\). Substituting these lower
bounds in~\eqref{eq:distance} yields
\begin{equation}\label{eq:excluded}
\begin{aligned}
 E(r,v)&\le -(1-r)/500 &&(r\notin\Jopen),\\
 E(r,v)&\le -(1-r)/3   &&(r\ge1/2).
\end{aligned}
\end{equation}

\section{The Bellman equation}\label{sec:bellman}

We first allow only ratios in \(J\). The advantage of this restriction
is that the next value of \(v\) is at most \(19v/50\). Writing the
unknown value as \(v^3(q(v)+e(v))\) leads to the operator
\[
 A_e(r,v)=E(r,v)+r^3e(rv),\qquad
 (\Bell e)(v)=\max_{r\in J}A_e(r,v).
\]
For \(e\in C[0,b]\), compactness gives attainment and uniform continuity
of \(A_e\) gives continuity of \(\Bell e\). Set \(L=2/5\) and
\(M=10^{-4}\), so every \(r\in J\) satisfies \(r<L\).

\begin{lemma}\label{lem:iteration}
Suppose \(e\in C^2[0,b]\), with one-sided derivatives at the endpoints,
and
\begin{equation}\label{eq:invariant}
 0\le e\le M,\qquad |e'|\le 1/10,\qquad |e''|\le 1.
\end{equation}
Then \(\Bell e\in C^2[0,b]\) satisfies~\eqref{eq:invariant}.
For each \(v\) the maximizing ratio is interior to \(J\), and
\((A_e)_{rr}\le-25\) on \(J\times[0,b]\).
\end{lemma}

\begin{proof}
At \(r=a\) we have \(A_e(a,v)=a^3e(av)\ge0\), while throughout \(J\)
\[
 A_e(r,v)\le (3/50)^2/80+L^3M<M.
\]
At either endpoint of \(J\), \eqref{eq:excluded} gives
\(A_e(r,v)\le -(1-L)/500+L^3M<0\). By Lemma~\ref{lem:poly},
\begin{align*}
 (A_e)_{rr}
 &=E_{rr}+6re(rv)+6r^2v e'(rv)+r^3v^2e''(rv)\\
 &\le -28+6LM+6L^2b/10+L^3b^2<-25.
\end{align*}
Thus there is a unique maximum at an interior point \(r_e(v)\).
The implicit function theorem applied to \((A_e)_r=0\) gives
\(r_e\in C^1[0,b]\). At the endpoints one can extend \(e\) by its
quadratic Taylor polynomials to apply the theorem.

Differentiating the value and the stationarity condition gives, at
\(r=r_e(v)\),
\[
 (\Bell e)'=(A_e)_v,\qquad
 (\Bell e)''=(A_e)_{vv}-\frac{(A_e)_{rv}^2}{(A_e)_{rr}}.
\]
Since \(E_v(a,v)=0\), the bound on \(E_{rv}\) gives
\(|E_v(r,v)|\le2|r-a|\le2/60\) on \(J\). The remaining estimates are
\begin{align*}
 |(A_e)_v|    &\le 2/60+L^4/10<1/10,\\
 |(A_e)_{vv}| &\le 1/10+L^5,\\
 |(A_e)_{rv}| &\le 2+4L^3/10+L^4b<3.
\end{align*}
In particular \(|(\Bell e)''|\le1/10+L^5+9/25<1\).
\end{proof}

For \(e,f\in C[0,b]\), comparison at the same ratio gives
\[
 \norm{\Bell e-\Bell f}\le L^3\norm{e-f}.
\]
By the contraction principle, the iterates \(e_0=0\),
\(e_{n+1}=\Bell e_n\) converge uniformly to the unique continuous
fixed point \(e\). They all satisfy~\eqref{eq:invariant}.

We record two regularity consequences. First, \(e\in C^1[0,b]\)
and \(|e'|\le1/10\). Indeed, at each point take a forward or backward
secant of length \(0<h<b/2\) contained in the interval. Its slope for
\(e_n\) differs from \(e_n'\) there by at most \(h/2\), since
\(|e_n''|\le1\). Hence
\[
 \norm{e_n'-e_k'}\le h+2\norm{e_n-e_k}/h.
\]
Taking \(h\) small and then \(n,k\) large proves uniform convergence
of the derivatives. Integration identifies the limit with \(e'\).

Second, call a function \(f\) \emph{\(c\)-strongly concave} if
\(f(x)+cx^2/2\) is concave. This property passes to uniform limits.
For differentiable \(f\) it implies that \(f'(x)+cx\) is nonincreasing
and that
\begin{equation}\label{eq:tangent}
 f(y)\le f(x)+f'(x)(y-x)-\frac{c}{2}(y-x)^2.
\end{equation}
By Lemma~\ref{lem:iteration}, \(A_{e_n}(\cdot,v)\) is
\(25\)-strongly concave on \(J\), so the same holds for
\(A_e(\cdot,v)\). The endpoint bounds in the lemma are uniform in
\(n\), and \(A_e(a,v)\ge0\). Denote the unique interior maximizer by
\(R(v)\). It depends continuously on \(v\). Indeed, if \(v_i\to v\),
every subsequential limit of \(R(v_i)\) maximizes \(A_e(\cdot,v)\).
Compactness of \(J\) and uniqueness force \(R(v_i)\to R(v)\).

\begin{proposition}\label{prop:bellman}
The function \(F(v)=v^3(q(v)+e(v))\) satisfies~\eqref{eq:bellman},
with unique maximizer \(u=vR(v)\). For \(v>0\), the function
\(u\mapsto F(u)+H(u,v)\) is \(25v\)-strongly concave on \(vJ\).
The function \(T+F\) is \(1/2\)-strongly concave on \([0,b]\)
and has a unique maximizer in \((0,b)\).
\end{proposition}

\begin{proof}
For \(v>0\) we have
\[
 F(rv)+H(rv,v)-F(v)=v^3\bigl(A_e(r,v)-e(v)\bigr).
\]
On \(J\) the fixed point equation gives the asserted maximum.
Multiplying by \(v^3\) and replacing \(r\) by \(u/v\) multiplies the
strong concavity constant by \(v\).

For \(r<1/2\) outside \(J\), the first estimate in~\eqref{eq:excluded}
gives \(A_e(r,v)\le-1/1000+M<0\le e(v)\). For \(1/2\le r<1\)
we need an estimate that vanishes at \(r=1\). Since \(e\ge0\),
\[
 r^3e(rv)-e(v)\le e(rv)-e(v)\le b(1-r)/10.
\]
The second estimate in~\eqref{eq:excluded} now gives
\(A_e(r,v)-e(v)\le-(1/3-b/10)(1-r)<0\).
This proves the unrestricted assertion.

Finally, by Lemma~\ref{lem:poly} and~\eqref{eq:invariant},
\[
 \frac{d^2}{dv^2}\bigl(W(v)+v^3e_n(v)\bigr)
 \le -1+6bM+6b^2/10+b^3<-1/2.
\]
The uniform limit \(T+F\) is therefore \(1/2\)-strongly concave.
Its derivative at zero is \(25/56\). Direct substitution gives
\(W'(b)<-1/10\), whereas
\(\bigl|3b^2e(b)+b^3e'(b)\bigr|\le3b^2M+b^3/10<1/100\).
Thus the derivative at \(b\) is negative, proving the last claim.
\end{proof}

\section{The maximizing sequence}\label{sec:attainment}

\begin{proof}[Proof of \eqref{eq:main} and \eqref{eq:ratio}]
Let \(t_0\) be the unique maximizer of \(T+F\) and define
\[
 t_{j+1}=t_jR(t_j)\qquad(j\ge0).
\]
By Proposition~\ref{prop:bellman}, \(0<t_0<b\) and all the ratios lie
in \(\Jopen\). Thus \(t_j\to0\), and summing the identities
\(H(t_{j+1},t_j)=F(t_j)-F(t_{j+1})\) gives the value
\((T+F)(t_0)\) in~\eqref{eq:main}.

For any admissible sequence \(s=(s_j)_{j\ge0}\), the series
in~\eqref{eq:main} converges by~\eqref{eq:linear}. Its loss from
the constructed value, including the terminal term, is
\begin{equation}\label{eq:loss}
\begin{aligned}
 &(T+F)(t_0)-(T+F)(s_0)\\
 &\qquad+\sum_{j=0}^\infty
 \bigl[F(s_j)-F(s_{j+1})-H(s_{j+1},s_j)\bigr].
\end{aligned}
\end{equation}
This follows by telescoping, since \(F(s_j)\to0\). The first difference
and all the summands are nonnegative. For equality,
Proposition~\ref{prop:bellman} forces \(s_0=t_0\) and
\(s_{j+1}=s_jR(s_j)\) at every step. This proves uniqueness.

For a finite chain starting at any \(v\in(0,b]\) and ending at zero,
telescoping bounds the sum of the \(H\)-terms by \(F(v)\).
Conversely, start at \(s_0=v\), follow \(s_{j+1}=s_jR(s_j)\) up to
\(s_k\), and append zero. The difference between \(F(v)\) and this
finite sum is \(F(s_k)-H(0,s_k)\), which tends to zero by continuity.
Thus \(F(v)\) is precisely the supremum for a fixed starting value.
In particular \(S=(T+F)(t_0)\), and Proposition~\ref{prop:finite}
proves~\eqref{eq:main}.

To determine the limiting ratio, put \(f_0=q(0)+e(0)\).
The normalized fixed point equation at zero reads
\[
 f_0=\max_{r\in J}\{30r(1-r)^2+r^3f_0\}.
\]
Since \(1-r^3>0\) on \(J\), the quotient in~\eqref{eq:leading} is at
most \(f_0\), with equality at \(R(0)\). Its unique maximizer is
\(\rho\in\Jopen\). By continuity, \(t_{j+1}/t_j=R(t_j)\to R(0)=\rho\).
\end{proof}

\begin{corollary}\label{cor:bounded}
For every integer \(h\ge1\) there is a number \(\delta_h>0\) such that
\[
 \limsup_{n\to\infty}
 \max_{\substack{\tree\text{ with }n\text{ leaves}\\
                  \text{at most }h\text{ spine vertices}}}
 d(\tree)\le I(A_5)-\delta_h.
\]
\end{corollary}

\begin{proof}
Maximize \(\val_{h-1}\) on the compact set
\(b\ge t_0\ge\cdots\ge t_{h-1}=0\), and denote its maximum by \(S_h\).
Since \(H(v,v)=0\), repeating entries has no effect, and padding with
zeros includes every shorter chain. If all entries vanish, the value
is \(T(0)<I(A_5)\) by Proposition~\ref{prop:bellman}. Otherwise, the
last positive entry \(v\) is followed by zero. This step loses
\(F(v)-H(0,v)>0\), since the unique maximizing successor is
\(vR(v)>0\). All other losses in the finite version of~\eqref{eq:loss}
are nonnegative. Applying this argument at a maximizing chain gives
\(S_h<I(A_5)\). Now use Proposition~\ref{prop:finite}
and~\eqref{eq:relax} with \(\delta_h=I(A_5)-S_h\).
\end{proof}

In the construction of Dossou-Olory and Wagner \cite{DW}, the original
path contains three internal vertices. At most one of the four
disjoint even trees can have mass greater than \(6/7\), and each child
of its root has at most \(\lceil n/2\rceil\le6n/7\) leaves for \(n\ge5\).
Hence \(h=4\) suffices. The gap in Corollary~\ref{cor:bounded} is
uniform even when the four branch sizes are optimized separately for
each \(n\). This strengthens the exclusion of fixed positive
proportions in \cite{Romman}.

\section{A rational enclosure}\label{sec:certificate}

We now certify the value of the maximum using a finite list of rational
parameters. The key point is that small derivatives of the finite sum
control the value lost at every step of the infinite recursion.

By Lemma~\ref{lem:poly} and the bounds on \(e,e'\),
\begin{equation}\label{eq:Fbounds}
 0\le F(v)\le5v^3,\qquad
 |F'(v)|=v^2|3q(v)+vq'(v)+3e(v)+ve'(v)|\le20v^2.
\end{equation}
For \(0<v<b\) write \(g_v(u)=F(u)+H(u,v)\) and \(u_*=vR(v)\).
Then \(g_v'(u_*)=0\) and
\begin{equation}\label{eq:envelope}
 F'(v)=H_v(u_*,v).
\end{equation}
Indeed, \(u_*\) remains feasible for all \(w\) near \(v\), so
\(F(w)-F(u_*)-H(u_*,w)\) has a local minimum of zero at \(w=v\).

By the \(25v\)-strong concavity of \(g_v\) on \(vJ\), for \(u\in vJ\)
we have
\begin{equation}\label{eq:local}
 |u-u_*|\le\frac{|g_v'(u)|}{25v},\qquad
 0\le F(v)-g_v(u)\le\frac{|g_v'(u)|^2}{50v}.
\end{equation}
The first bound uses monotonicity of \(g_v'(u)+25vu\). The second
follows by maximizing the quadratic on the right of~\eqref{eq:tangent}.
By~\eqref{eq:envelope} and the bound on \(K\) in Lemma~\ref{lem:poly},
\begin{equation}\label{eq:propagate}
 |F'(v)-H_v(u,v)|
 \le18v|u-u_*|\le\frac{18}{25}|g_v'(u)|.
\end{equation}
Thus the error in using \(H_v(u,v)\) for \(F'(v)\) is at most the
magnitude of the derivative at the chosen successor.

\begin{lemma}\label{lem:residual}
Let \(m\ge1\), \(0<z_0<b\) and \(z_{i+1}/z_i\in J\) for \(0\le i<m\).
Put
\[
 B=T(z_0)+\sum_{i=0}^{m-1}H(z_{i+1},z_i),\qquad
 B_i=\frac{\partial B}{\partial z_i},\qquad
 D=20z_m^2+\sum_{i=0}^m|B_i|.
\]
Then
\begin{equation}\label{eq:certificate}
 0\le I(A_5)-B\le
 5z_m^3+D^2\left(1+\sum_{i=0}^{m-1}\frac{1}{50z_i}\right).
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
 d_m=|F'(z_m)|,\qquad
 d_i=|F'(z_i)-H_v(z_{i+1},z_i)|\quad(0\le i<m).
\]
We have \(d_m\le20z_m^2\) by~\eqref{eq:Fbounds}. For \(i<m\),
the expressions \(g_{z_i}'(z_{i+1})\) and \(B_{i+1}\) both contain
\(H_u(z_{i+1},z_i)\). Their other terms are \(F'(z_{i+1})\) and the
derivative in the second argument of the next summand of \(B\),
respectively, with the latter term zero if \(i+1=m\). Hence
\[
 d_i\le |g_{z_i}'(z_{i+1})|\le |B_{i+1}|+d_{i+1}
\]
by~\eqref{eq:propagate}. Backward induction gives
\begin{align*}
 |g_{z_i}'(z_{i+1})|&\le20z_m^2+\sum_{k=i+1}^m|B_k|\le D,\\
 |(T+F)'(z_0)|&\le |B_0|+d_0\le D.
\end{align*}
The outer loss is at most \(D^2\) by~\eqref{eq:tangent} with \(c=1/2\).
The full difference is
\begin{align*}
 I(A_5)-B
 ={}& I(A_5)-(T+F)(z_0)+F(z_m)\\
    &+\sum_{i=0}^{m-1}\bigl[F(z_i)-g_{z_i}(z_{i+1})\bigr].
\end{align*}
Every term is nonnegative. Bounding the tail by~\eqref{eq:Fbounds}
and the sum by~\eqref{eq:local} proves~\eqref{eq:certificate}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Take \(m=20\) and \(z_i=N_i/10^{19}\), where the integers \(N_0\)
through \(N_{20}\) are listed in row order.
\[
\begin{array}{rrr}
 776373940105712148 & 283944022274728022 & 103902488485603182\\
 38027272285250868 & 13918459891368292 & 5094444788671830\\
 1864687499033218 & 682521828178851 & 249820171485973\\
 91440508207503 & 33469546134329 & 12250703762561\\
 4484068740996 & 1641283064776 & 600751295606\\
 219890235427 & 80485412194 & 29459705495\\
 10783000599 & 3946852148 & 1444648151
\end{array}
\]
Direct rational evaluation gives
\begin{equation}\label{eq:floors}
\begin{gathered}
 z_0<b,\qquad \frac7{20}<\frac{z_{i+1}}{z_i}<\frac{19}{50}
       \quad(0\le i<m),\qquad 10^{-10}<z_m<2\cdot10^{-10},\\
 \left\lfloor10^{27}B\right\rfloor=247155027605782346639433549,
 \qquad \left\lfloor10^{20}D\right\rfloor=87.
\end{gathered}
\end{equation}
To reproduce these integers, initialize \(B=T(z_0)\), \(B_0=T'(z_0)\)
and \(B_i=0\) for \(1\le i\le m\). For each \(i=0,\ldots,m-1\) put
\(u=z_{i+1}\), \(v=z_i\), \(w=v-u\). Add \(H(u,v)\) to \(B\),
\(H_u(u,v)\) to \(B_{i+1}\) and \(H_v(u,v)\) to \(B_i\), using
\begin{align*}
 H_u(u,v)&=-P'(w)+30w(v-3u)(1-v)^2,\\
 H_v(u,v)&=P'(w)+60uw(1-v)(1-v-w),\\
 P'(w)&=\frac{60}{7}w^3-10w^4,\qquad
 T'(v)=\frac{5}{56}(v-1)^3(77v-5).
\end{align*}
Form \(D\) after all additions.

Since \(D<10^{-18}\) and \(z_i\ge z_m>10^{-10}\),
Lemma~\ref{lem:residual} gives
\[
 0\le I(A_5)-B
 <5(2\cdot10^{-10})^3+10^{-36}\left(1+\frac{20}{50\cdot10^{-10}}\right)
 <5\cdot10^{-27}.
\]
Together with the floor of \(10^{27}B\) in~\eqref{eq:floors}, this
proves~\eqref{eq:decimal}.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}